\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,hmargin=1.05in,top=0.97in,bottom=0.98in,headsep=0.19in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{libertine}
\usepackage[libertine]{newtxmath}
\usepackage{microtype,tikz}
\usepackage{epstopdf-base}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
  pdfauthor={Josh Winters},
  pdftitle={Sharp cut bounds for Ptolemy--Zhou metrics},
  pdfsubject={Sharp rounding factors for maximum cut and maximum three-cut},
  pdfkeywords={Ptolemy inequality, maximum cut, tripod, graph tensor}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\one}{\mathbf 1}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\tr}{\mathsf T}
\newcommand{\BP}{B_{\mathrm{PZ}}}
\newcommand{\US}{U_{\mathrm{SDP}}}
\newcommand{\cat}{\mathrm{CAT}(0)}
\newcommand{\src}[3]{\href{https://github.com/openai/math/blob/3344da59991ed94f9ba711217b29c1d760badfa6/lean/OAI/LinearAlgebra/SpectralBooks/#1.lean\##2}{#3}}
\ifdefined\pdfglyphtounicode
  \newcommand{\mapdelimiter}[2]{%
    \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
    \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
  \mapdelimiter{parenleft}{0028}\mapdelimiter{parenright}{0029}
  \mapdelimiter{bracketleft}{005B}\mapdelimiter{bracketright}{005D}
  \mapdelimiter{floorleft}{230A}\mapdelimiter{floorright}{230B}
  \mapdelimiter{ceilingleft}{2308}\mapdelimiter{ceilingright}{2309}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationtext.1}{2211}
\fi
\allowdisplaybreaks[1]
\begin{document}
\title{Sharp cut bounds for Ptolemy--Zhou metrics}
\author{Josh Winters}
\date{17 December 2026}
\begin{abstract}
Let $D$ be a finite Ptolemy pseudometric with $2\pi^\tr D\pi\le1$
for every probability vector $\pi$. There is a distribution on
cuts that separates each pair $i,j$ with probability at least
$D_{ij}/\sqrt2$. More generally, one can assign sites to any
tight tripod with prescribed marginals and retain at least this
much distance in expectation. Thus the Ptolemy--Zhou relaxation is
at most $\sqrt2$ times the maximum cut and at most $3/(2\sqrt2)$
times the maximum three-cut. One sequence of unweighted graphs
shows both constants are sharp, even for metrics that on every
subset of bounded size are Euclidean and admit mutually consistent
cut distributions. Near equality forces six sites approaching a
regular octahedron. Four price laws on $\mathrm{CAT}(0)$ extensions
of six-site subsets exclude this limit. Under the stated spectral
assumptions this yields a uniform strict improvement for weighted
graph tensor exponents.
\end{abstract}
\maketitle

\section{The rounding problem}

How much of a finite metric can a single random cut retain
simultaneously on every pair? We study this question for a class
arising in the asymptotic rank of graph tensors. Its two constraints
have different roles. One controls distances on four sites. The
other controls the average distance between two independent samples
from any distribution on the sites.

Let $I$ be a nonempty finite set of sites. For nonnegative weights
$w$ on unordered pairs write $w\cdot D=\sum_{i<j} w_{ij}D_{ij}$.
Write $C_k(w)$ for the maximum weight separated by an assignment
of $I$ to at most $k$ labels. A \emph{unit cut} is the table of
indicators of separation by a two-label assignment. We allow
the trivial cut.

Following Wang, Cao, Li and Gao \cite[\S2]{Wang}, a
\emph{Ptolemy--Zhou} pseudometric $D$ obeys
\begin{align}
 D_{AB}D_{CE}&\le D_{AC}D_{BE}+D_{AE}D_{BC}
                  &&(A,B,C,E\in I), \label{eq:pt}\\
 Z(D)&:=\max_{\pi\ge0,\ \one^\tr\pi=1}2\pi^\tr D\pi\le1 .
                   \label{eq:z}
\end{align}
Write $\BP(w)$ for the maximum of $w\cdot D$ over this class.
The class is closed, and \eqref{eq:z} on two equally weighted
points gives diameter at most one, hence compactness. Unit cuts
belong to it. For a cut whose sides have masses $x$ and $1-x$,
the quadratic expression in \eqref{eq:z} equals $4x(1-x)$.

A \emph{tripod} $R$ is a pseudometric on two or three labels, with
$R_{ij}=r_i+r_j$ for $i\ne j$ and $r_i\ge0$. Every pseudometric
on these labels has this form by the triangle inequalities. We call
$(R,q)$ \emph{tight} if $q$ is a positive probability vector with
$Rq=\one/2$. Then $Z(R)=1$, since for $\one^\tr b=0$,
\begin{equation}\label{eq:arms}
 b^\tr Rb=-2\sum_i r_i b_i^2,\qquad
 (q+b)^\tr R(q+b)=1/2+b^\tr Rb .
\end{equation}

\begin{theorem}[Prescribed marginals]\label{thm:main}
For any finite Ptolemy--Zhou pseudometric $D$ and any tight $(R,q)$,
there is a joint assignment $(X_i)_{i\in I}$ to the labels of $R$
with each $X_i$ of law $q$ and
\begin{equation}\label{eq:round}
 D_{ij}\le\sqrt2\,\E R_{X_i X_j}\quad\text{for all }i,j\in I .
\end{equation}
Consequently
\begin{equation}\label{eq:cuts}
 \BP(w)\le\sqrt2\min\{C_2(w),\tfrac34 C_3(w)\}.
\end{equation}
\end{theorem}

Indeed, the balanced unit cut and the equilateral tripod of side
$3/4$ with uniform masses are both tight. The same joint law in
\eqref{eq:round} works on every pair. The marginal constraint also
allows us to attach more sites to a given tripod assignment. Each
new label drawn from $q$ independently of the old assignment has
expected distance $1/2$ to each old label (Corollary~\ref{cor:merge}).

We compare two more objectives. Let $L_3(w)$ be the maximum of
$w\cdot D$ over tables $D_{ij}=R_{\ell(i)\ell(j)}$ for tripods $R$
with $Z(R)\le1$ and arbitrary label assignments $\ell$. We call
such a table a pullback. This is the metric form of the
three-block bound \cite[Theorem~4]{Wang}. With $J$ the all-ones
matrix, write
\[
 \US(w)=\max\{w\cdot (J-G)/2:G\succeq0,\ G_{ii}=1\}
\]
for the semidefinite relaxation of maximum cut. Both objectives
dominate $C_2$.

\begin{theorem}[Sharpness]\label{thm:sharp}
Over nonzero weighted graphs of all finite orders,
\[
 \sup\frac{\BP}{C_2}=\sup\frac{\BP}{L_3}
 =\sup\frac{\BP}{\US}=\sqrt2,\qquad
 \sup\frac{\BP}{C_3}=\frac{3}{2\sqrt2}.
\]
A single sequence of simple unweighted graphs realizes all four
limits. The witnessing tables $D$ can be chosen to be metrics
with the following properties for $k$ tending to infinity.
Each restriction to at most $k$ sites embeds isometrically in
Euclidean space and is the expectation of a random unit cut. One can
choose the laws consistently under restriction to smaller sets.
For each fixed
tight $(R,q)$ the factor in \eqref{eq:round} is sharp as well.
\end{theorem}

\subsection*{Relation to graph tensors and earlier work}
Zhou's quadratic inequality \cite[Lemma~5.1]{Zhou} gives
\eqref{eq:z} for spectral distances. Combining this with the
spectral geometry of \cite{Geometry}, Wang et al.\ place the
weighted graph tensor exponent between $L_3$ and $\BP$
\cite[Lemma~1 and Proposition~3]{Wang}. They prove $\BP\le(100/93)L_3$ when
deleting at most two edges makes the support bipartite, and give
a weighted six-site example with $\BP>L_3$
\cite[Theorem~29 and \S9.2]{Wang}. Tomar gives an unweighted
seven-site separation even for distances in a $\cat$ space
\cite[Theorem~8.15]{Tomar}. Jiang reports a strict gap between
$\BP$ and the exponent on a weighted six-site graph \cite{Jiang}.
For the Petersen graph see Bronder \cite{Bronder}. Lepiarz
\cite{Lepiarz,LepiarzLine} and Grenfell \cite{Grenfell} bound the
additive deficit from the triangle bound on graphs with a triangle
decomposition, including line graphs of class-two cubic graphs.

Here we seek the best constants independent of the support.
Our first step samples edges in proportion to length, as in the
endpoint distribution of \cite[\S9.1]{Wang}. A four-point
inequality connects this sampling rule to a second one, with bias
proportional to squared length. This gives the correlation needed
to round to a prescribed tripod. For sharpness we adapt the
high-girth constructions of \cite{FK,STT,CMM} by taking square
roots of local cut probabilities and controlling \eqref{eq:z}
globally. These arguments use only finite metrics and probability.

Section~\ref{sec:gap} shows that the two constants in
\eqref{eq:cuts} improve strictly and uniformly for tables
carrying geometric prices. The application to graph tensors,
conditional on the stated spectral inputs, is uniform across
fields and orders. Whether the exponent always equals $L_3$
remains open here.

\section{Two edges and a correlation}\label{sec:point}

The goal is a bounded random vector $h$ for which the two
ends of an edge have negative correlation on average. We will
use the normalized difference of distances to two random sites.
To estimate the correlation, take two ordered pairs $AB,CE$,
allowing repetitions. Use
$d=D_{AB}$, $e=D_{CE}$ and the cross distances
\[
 \begin{pmatrix} a&b\\ f&g\end{pmatrix}
 =\begin{pmatrix}D_{AC}&D_{AE}\\D_{BC}&D_{BE}\end{pmatrix}.
\]
We will compare their mean with the two products of differences
across rows and columns. Set
\[
 p=2de,\qquad t=(a+b+f+g)/2,\qquad
 V=-(a-b)(f-g)-(a-f)(b-g).
\]

\begin{lemma}\label{lem:point}
In any Ptolemy pseudometric of diameter at most one,
\begin{equation}\label{eq:point}
 V+\tfrac{31}{10}p(t-1)
 \ \ge\ \tfrac{31}{20}(p-1)+\tfrac38(p-1)^2 .
\end{equation}
Equality holds exactly when $p=1$ and $a=b=f=g=1/2$.
\end{lemma}

\begin{proof}
Put $u=t/2$, $v=(a-b-f+g)/4$, $s=(a+b-f-g)/4$ and
$z=(a-b+f-g)/4$. Expansion and \eqref{eq:pt} give
\[
 V=8v^2-4s^2-4z^2,\qquad
 de\le ag+bf=2(u^2+v^2-s^2-z^2).
\]
Thus $p-t^2\le4v^2$ and $V\ge p-t^2+4v^2$, giving both
lower bounds $p-t^2$ and $2(p-t^2)$. Also the
two products in $V$ have magnitude at most $e^2$ and $d^2$,
respectively. Since $(1-d^2)(1-e^2)\ge0$,
\[
 V\ge\max\{2(p-t^2),p-t^2,-1-p^2/4\}.
\]
By triangle inequalities $t\ge\max(d,e)\ge\sqrt{p/2}$, and
$0\le p\le2$. Replace $V$ in \eqref{eq:point} by the displayed
maximum and subtract the right side. For fixed $p$, the result
is concave in $t$ on each of the first two intervals with endpoints
$\sqrt{p/2},\sqrt p,1+p/2$, then nondecreasing. It suffices to
check the three endpoints.
\begin{itemize}
\item At $t=\sqrt{p/2}=x$, forty times the difference is
\[
 47-232x^2+248x^3-60x^4
 =3-40y+(152-8y-60y^2)y^2,\qquad y=1-x.
\]
For $0\le y\le2/5$ the coefficient in parentheses is at least
$139$, giving a positive quadratic by its discriminant. On $[2/5,1]$
it is at least $84$, giving a positive increasing quadratic there.
\item At $t=\sqrt p=x$ the difference is
\[
 (x-1)^2\big[\tfrac{31}{20}(2x+1)-\tfrac38(x+1)^2\big].
\]
The bracket is concave and strictly positive at both ends of
$[0,\sqrt2]$.
\item At $t=1+p/2$ the difference is
$(37p^2-32p+7)/40>0$.
\end{itemize}
Thus equality requires $p=t=1$ and $V=0$. Then $s^2+z^2=2v^2$
while $de=2u^2$ forces $s^2+z^2\le v^2$. Hence $s=z=v=0$.
The converse follows by substitution.
\end{proof}

\subsection*{Two ways of sampling an edge}
Fix a Ptolemy--Zhou table and normalize the weights to sum one.
Draw $AB,CE$ independently from
$w$ with uniform orientations, and put
\[
 m=\sqrt2\,\E d=\sqrt2\,w\cdot D,\qquad T=2\E d^2 .
\]
Then $\E p=m^2$, $\E p^2=T^2$ and $m^2\le T\le2$.
For $m>0$ consider two changes to the edge law.

First bias each draw by its length. A uniform endpoint from each
edge gives independent samples from the distribution
$\mu_i=\sum_{j\ne i}w_{ij}D_{ij}/(2w\cdot D)$.
Their conditional mean distance given the edges is $t/2$.
Thus $\mu^\tr D\mu=\E(pt)/(2\E p)$, with expectations taken
under the original law. Therefore \eqref{eq:z} gives
$\E[p(t-1)]\le0$. Lemma~\ref{lem:point} implies
\begin{equation}\label{eq:expect}
 \E V\ \ge\ B(m,T):=\tfrac{31}{20}(m^2-1)+\tfrac38(T^2-2m^2+1).
\end{equation}

Next draw just $CE$ with bias proportional to $e^2$, leaving $AB$
unchanged. Denote expectation under this law by $\E_*$ and set
\[
 h_i=(D_{iC}-D_{iE})/e,\qquad H=-\E_* h_Ah_B .
\]
The chosen edge has positive length and $|h_i|\le1$.
The factor $e^2$ cancels the two denominators. On edges with
$e=0$ the corresponding differences vanish. By exchangeability
under the original law the two products in $V$ have equal
expectations. Hence
\begin{equation}\label{eq:corr}
 TH=-2\E[(a-b)(f-g)]=\E V\ge B(m,T).
\end{equation}
For $m\ge1$,
\begin{equation}\label{eq:slack}
 B(m,T)\ge 3T(1-1/m)+(m^2-1)/20 .
\end{equation}
Indeed, the derivative in $T$ of the difference is
$3T/4-3(1-1/m)\ge0$, using $T\ge m^2$ and
$m^3-4(m-1)=m(m-2)^2+4(m-1)^2$. At $T=m^2$ the difference
is $\tfrac38(m-1)^2((m+1)^2-4)\ge0$.

\section{Rounding to a prescribed tripod}\label{sec:round}

Write $S_{R,q}(w)$ for the largest expected score
$\sum_{i<j}w_{ij}\E R_{X_iX_j}$ over assignments with marginals $q$.
Independent labels give $S_{R,q}(w)\ge1/2$ for weights of total one.

\begin{lemma}\label{lem:label}
Let $w$ have total weight one and $h\in[-1,1]^I$ be a random vector with
$H=-\sum_{i<j}w_{ij}\E h_i h_j>0$. Then for every tight $(R,q)$,
\[
 S_{R,q}(w)\ge \frac{3}{2(3-H)} .
\]
\end{lemma}

\begin{proof}
We encode the correlation in a shared random perturbation of the
label probabilities. The center of this perturbation can itself
be random, which will be useful for nearly equal masses.
Choose a random probability vector $q'$ and vector $b$ jointly,
independently of $h$, with $\E q'=q$, $\sum b_i=0$ and
$|b_i|\le q'_i$ in label coordinates. Given these vectors, $h$
and one independent fair sign $\epsilon$ shared by all sites,
draw labels independently from the respective probability vectors
$q'+\epsilon h_i b$. Each marginal is $q$. Averaging over the sign
and then the other randomness gives score
\begin{equation}\label{eq:score}
 \E\big[(q')^\tr Rq'-H b^\tr Rb\big].
\end{equation}
Set $\alpha=1/(3-H)\in(1/3,1/2]$. For two labels tightness forces
$q=(1/2,1/2)$ and $R_{12}=1$. Taking $q'=q$ and $b=(1/2,-1/2)$
gives $(1+H)/2\ge3\alpha/2$.

For three labels order $q_1\ge q_2\ge q_3$. Multiplying each
contact equation by the corresponding mass and combining gives
\[
 2q_1q_2R_{12}=(1-2q_3)/2
\]
and its cyclic variants. Thus $q_1\le1/2$. Also
$r_i(1-2q_i)=1/2-\sum_j r_j q_j$ for every $i$, so
$r_1\ge r_2\ge r_3$, including the case $q_1=1/2$ when
$r_2=r_3=0$.

If $q_1\ge\alpha$ take $q'=q$ and
$b=(q_1,-q_2,q_2-q_1)$. This is admissible since
$q_1-q_2\le q_3$. By \eqref{eq:arms},
\[
 -b^\tr Rb=2\sum r_i b_i^2
 \ge 2q_1q_2(r_1+r_2)
 =(1-2q_3)/2\ge q_1/2\ge\alpha/2 .
\]
The first inequality uses $(q_1-q_2)(r_1q_1-r_2q_2)\ge0$.
The score is at least $(1+\alpha H)/2=3\alpha/2$.

Otherwise choose label $k$ with probability
$\theta_k=(\alpha-q_k)/(3\alpha-1)$. Set $q'_k=1-2\alpha$,
both other entries equal to $\alpha$, $b_k=0$ and the other
entries of $b$ equal to $\alpha,-\alpha$. Then $\E q'=q$,
$\operatorname{Var}(q'_i)=(\alpha-q_i)(q_i-1+2\alpha)$ and
$\E b_i^2=\alpha^2(1-\theta_i)$. By \eqref{eq:arms} the excess
of \eqref{eq:score} over $1/2$ is
\[
 2\sum_i r_i\{H\alpha^2(1-\theta_i)
       -(\alpha-q_i)(q_i-1+2\alpha)\}
 =2\sum_i r_i q_i(q_i-1+2\alpha),
\]
using $H\alpha=3\alpha-1$. As $2\sum r_iq_i(1-q_i)=1/2$,
the full score is $4\alpha\sum r_i q_i$. The sequences $r_iq_i$
and $q_i$ have the same order, giving
$\sum r_i q_i^2\ge(\sum r_i q_i)/3$ by the sum inequality of
Chebyshev. Hence $\sum r_i q_i\ge3/8$, as needed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For any normalized objective the desired score is $m/2$.
If $m\le1$ use independent labels. If $m>1$,
\eqref{eq:corr}--\eqref{eq:slack} give $H\ge3(1-1/m)>0$.
Lemma~\ref{lem:label} gives the required score. By homogeneity
this proves $w\cdot D\le\sqrt2\,S_{R,q}(w)$ for every $w\ge0$.

The expected distance tables with marginals $q$ form a compact
convex polytope. Its downward closure, the sum with the nonpositive
orthant, is closed and convex. Any functional strictly separating
$D/\sqrt2$ from this set would have nonnegative coefficients and
violate the preceding bound. This proves \eqref{eq:round}.
\end{proof}

We now use the common marginals to extend a given decomposition.

\begin{corollary}\label{cor:merge}
Suppose $I=S\sqcup W$ with $W\ne\varnothing$. Let $D$ be a
symmetric table on $I$ such that $D|_S$ is a convex combination of
pullbacks of tight tripods, possibly with different masses.
If $D|_W$ is a Ptolemy pseudometric, $Z(D|_W)\le1/\sqrt2$ and $D_{ij}\le1/2$
for $i\in S,j\in W$, the combination extends to one on $I$
which dominates $D$ entrywise.
\end{corollary}

\begin{proof}
For $S=\varnothing$ use any tight tripod. Otherwise condition
on a sampled tripod and assignment of $S$. Apply
Theorem~\ref{thm:main} to $\sqrt2 D|_W$ with this tripod.
Each cross pair has conditional mean distance $1/2$ by tightness.
The claim follows by averaging.
\end{proof}

\section{Sharpness on graphs of large girth}\label{sec:graphs}

We want every cut to separate nearly the same fraction of edges
as of uniform pairs. At the same time we want short paths between
a bounded number of vertices to form a forest. The first condition
will control all four denominators and the second will allow long
metric distances on the edges.
For an unweighted graph on $n$ vertices with $M>0$ edges write
\[
 \mathcal E(B)=M^{-1}\sum_{ij\in E}B_{ij},\qquad
 \mathcal U(B)=n^{-2}\sum_{i,j=1}^n B_{ij}
\]
for the edge and independent uniform pair averages of a symmetric
matrix.

\begin{lemma}\label{lem:graphs}
For every integer $g\ge3$ and $\varepsilon>0$ there are simple unweighted
graphs with at least one edge and girth greater than $g$ satisfying
\begin{equation}\label{eq:sign}
 |(\mathcal E-\mathcal U)(\sigma\sigma^\tr)|\le\varepsilon
 \qquad(\sigma\in\{-1,1\}^n).
\end{equation}
\end{lemma}

\begin{proof}
Take independent edge probability $p=n^{-1+1/(2g)}$ and
$\mu=p\binom n2$. For each cut, its size differs from its mean
by more than $\gamma\mu$ with probability at most
$2\exp(-\gamma^2\mu/3)$ for $0<\gamma<1$, by Bernstein's inequality.
The same holds for the total edge count. A union bound over all
cuts works for fixed $\gamma$ since $\mu/n\to\infty$.
The expected number of cycles of lengths at most $g$ is at most
$\sum_{j=3}^g(np)^j=O_g(\sqrt n)$. Thus with probability tending
to one we may destroy all such cycles by deleting $o(\mu)$ edges.
For every cut of size $s$ on one side, its fraction of the remaining
edges is $2s(n-s)/n^2+O(\gamma)+o(1)$ uniformly for $\gamma<1/2$.
A sign product is one minus twice the corresponding cut. Choosing
$\gamma$ sufficiently small and then $n$ large proves the lemma.
\end{proof}

Here are the consequences of \eqref{eq:sign} for the denominators
in Theorem~\ref{thm:sharp}. Along any sequence with
$\varepsilon\to0$,
\begin{equation}\label{eq:small}
 C_2/M\longrightarrow1/2,\quad C_3/M\longrightarrow2/3,\quad
 L_3/M\longrightarrow1/2,\quad \US/M\longrightarrow1/2 .
\end{equation}
Indeed a cut has discrepancy at most $\varepsilon/2$, and a
three-label separation is half the sum of its three block cuts.
The uniform pair averages are at most $1/2$ and $2/3$ respectively.
Independent uniform labels attain these bounds in expectation
on \emph{edges}. A pullback of a tripod
with $Z(R)\le1$ is a sum of at most three block cuts with coefficients
$r_i\le1$, and its uniform pair average is at most $1/2$ by the
mass bound on block frequencies. This proves the assertion for
$L_3$ as well.

For the SDP let $G$ be a Gram matrix of unit vectors. Signs of
their inner products with a standard Gaussian have correlation
matrix $K=(2/\pi)\arcsin G$ entrywise, since a random hyperplane
separates two vectors with probability their angle divided by $\pi$
\cite[\S4]{AN}. Every entrywise power $K^{\circ j}$ for positive
integer $j$ is again a sign correlation matrix, by multiplying
independent copies of the signs. Each therefore has discrepancy at
most $\varepsilon$. The series for $G=\sin(\pi K/2)$ gives
\[
 \mathcal E(G)\ge\mathcal U(G)-\varepsilon\sinh(\pi/2)
                 \ge-\varepsilon\sinh(\pi/2).
\]
Here $\mathcal U(G)$ is the squared norm of the mean vector.
Since $\US\ge C_2$, this proves the last limit in \eqref{eq:small}.

\subsection*{Local cut representations}
We use the alternating distance kernel of Fernandez de la Vega
and Kenyon-Mathieu \cite[Definition~1 and Proposition~2.1]{FK}.
Their result gives gaps approaching two for fixed orders of local
cut inequalities. Related constructions for stronger hierarchies
and local vector representations appear in \cite{STT,CMM}.
We give details to control both Euclidean distances and the global
mass test.

Fix $k\ge4$, take $\lambda=\rho=1-1/k$, and choose an integer $h$
with
\begin{equation}\label{eq:budget}
 2\lambda\binom k2 \rho^h<1-\lambda .
\end{equation}
Use Lemma~\ref{lem:graphs} with $g=h\binom k2$ and
$\varepsilon=1/k$. On the full vertex set define
\[
 T_{ij}=(-\rho)^{\operatorname{dist}_G(i,j)},\qquad
 H=(1-\lambda)I_n+\lambda T ,
\]
taking $T_{ij}=0$ for vertices in different components.

\begin{lemma}\label{lem:kernel}
Every principal submatrix of $H$ of order at most $k$ is a
positive definite sign correlation matrix.
\end{lemma}

\begin{proof}
For a set $S$ of at most $k$ vertices choose one shortest path
for every pair in $S$ of graph distance at most $h$. Their union,
including isolated vertices of $S$, has at most $g$ edges and is
a forest $F$. Place independent fair signs at the roots and multiply
along each edge by a fresh independent sign of mean $-\rho$.
The correlations $T^F$ on $S$ are the alternating kernel for
forest distances. They agree with $T$ on short pairs. For other
pairs the error is at most $2\rho^h$, since forest distances are
at least graph distances.

Put $B=\lambda(T|_S-T^F)$ and $b=\sum_{i<j}|B_{ij}|$ on $S$.
Give the forest law weight $\lambda$. For each nonzero $B_{ij}$
give weight $|B_{ij}|$ to independent fair signs except that
sign $j$ is sign $i$ times $\operatorname{sgn}(B_{ij})$.
This corrects exactly that pair. Give the remaining weight
$1-\lambda-b$, positive by \eqref{eq:budget}, to independent
fair signs. The mixture has correlation $H|_S$, positive
definite because the last term contributes a positive multiple
of the identity.
\end{proof}

\subsection*{Square roots and the global mass}
To ensure consistency, change the correlations as in
\cite[Theorem~3.1]{CMM}. On each small set $S$ take signs of
a centered Gaussian vector with covariance $H|_S$. The
distribution on any subset depends only on the corresponding
covariance submatrix. The sign correlations are
$K=(2/\pi)\arcsin H$ entrywise. Each local $K$ is positive
definite since the nonsingular Gaussian gives positive
probability to every sign pattern.

Define entrywise
\[
 A_{ij}=(1-K_{ij})/2,\qquad D^0_{ij}=\sqrt{1-K_{ij}}/2 .
\]
On each $S$ as above, $A$ is the expectation of the resulting
cut. Also $D^0$ is Euclidean on $S$, realized by
the Gram vectors of $K|_S$ divided by $\sqrt8$. These are distinct
by positive definiteness. Hence $D^0$ is a metric satisfying Ptolemy
globally, since the test uses only four points. For Euclidean
points, Ptolemy follows by applying the triangle inequality after
inversion about the fourth point, which divides each distance
by the product of the two distances to the center.

The table $D^0$ is also a convex combination of cuts on every such
$S$. Indeed
\[
 1-\sqrt{1-x}=\sum_{j\ge1}c_j x^j,\qquad c_j>0,\qquad
 \sum_{j\ge1}c_j=1
\]
by the binomial series and monotone convergence at one. The series
converges absolutely on $[-1,1]$. Draw $j$ with probabilities
$c_j$ and multiply $j$ independent copies of the Gaussian signs
coordinatewise. The sign correlations are
$\sum_j c_j K^{\circ j}=J-2D^0$ on $S$, so the cut has
expectation $D^0|_S$. This operation preserves consistency
under restriction. The local correlation matrices are positive
definite since $c_1>0$.

Every unit cut satisfies \eqref{eq:z}, so both $A$ and $D^0$
pass that test on all subsets of size at most $k$. For an arbitrary
probability vector $\pi$, let $\widehat\pi$ be the empirical
distribution of $k$ independent draws from $\pi$. For either
table $B$, the diagonal vanishes, so
\[
 (1-1/k)2\pi^\tr B\pi=\E\,2\widehat\pi^\tr B\widehat\pi\le1 .
\]
Consequently $D=(1-1/k)D^0$ is feasible globally, and retains
the consistent local laws by mixing in the zero cut with
probability $1/k$ on each set.

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
On every edge, $H_{ij}=-\lambda\rho\to-1$ as $k\to\infty$.
Thus $K_{ij}\to-1$ and $D_{ij}\to1/\sqrt2$ uniformly on edges.
Equation~\eqref{eq:small} and Theorem~\ref{thm:main} now give all
the stated suprema. Since $S_{R,q}(w)\le L_3(w)$ for every tight
target, the same examples force the factor in \eqref{eq:round}.
\end{proof}

Without Ptolemy the sharp ratio to $C_2$ rises to two. The metric
$(1-1/k)A$ passes the global mass and local cut tests, with edge
lengths tending to one. Random cuts give the converse.

Every principal submatrix of $J-2D$ of order at most $k$ is
positive definite. For large $k$ the full matrix cannot be
$P+N$ with $P\succeq0$ and $N$ entrywise nonnegative. Otherwise
$P+\operatorname{diag}(N_{ii})$ would score at least $w\cdot D$
in the SDP, contradicting \eqref{eq:small}. See
\cite[Proposition~5.3]{Spectral} for the corresponding criterion
on spectral tables.

\section{Near equality and geometric prices}\label{sec:gap}

Near equality in either cut bound forces the six-point limit
shown in Figure~\ref{fig:pairs}. Indeed the prescribed-marginal
optima for the two uniform targets are $C_2$ and $3C_3/4$.
Randomly permute the labels of an optimal assignment to obtain
the required marginals.

\begin{lemma}\label{lem:limit}
Suppose $w\cdot D/S_{R,q}(w)\to\sqrt2$ along a sequence of
Ptolemy--Zhou tables, tight targets and objectives of total weight
one. Along a subsequence there are three pairs of sites of lengths
tending to $1/\sqrt2$ with all twelve cross distances tending to
$1/2$.
\end{lemma}

\begin{proof}
Let $S=S_{R,q}(w)$. We have $m/(2S)\to1$ and $S\ge1/2$.
Pass to limits of $m,S,T,H$ along a subsequence, writing the
same letters for limiting values. Then $m=2S\ge1$ and $T\ge m^2$.
If $m>1$, the strict term in \eqref{eq:slack} forces
$H>3(1-1/m)$ in the limit, so Lemma~\ref{lem:label} gives
$S>m/2$, a contradiction. Thus $m=1$, $S=1/2$ and the same lemma
gives $H\le0$. Equation~\eqref{eq:corr} now implies
$TH\ge3(T^2-1)/8\ge0$, whence $T=1$ and $H=0$.

In particular $\E(\sqrt2 d-1)^2\to0$.
The expected nonnegative slack in \eqref{eq:point} tends to zero,
since it is bounded above by $TH-B(m,T)$ before passage to the
limit. Sample three independent edges and sum their squared length
errors and the three pairwise slacks. Choose a triple with sum at
most the expectation, which tends to zero. Pass to a subsequence
on which all fifteen distances converge. Each limiting pair of
edges gives equality in Lemma~\ref{lem:point}, proving the claim.
All six sites are eventually distinct since the limiting
distances are positive.
\end{proof}

\begin{figure}[!hb]
\centering
\begin{tikzpicture}[x=1cm,y=.83cm,font=\small,
    sample/.style={teal!80!black,densely dashed,line width=.95pt},
    side/.style={black!70,line width=.6pt}]
\begin{scope}
\coordinate (A) at (-1.15,.78);
\coordinate (B) at (1.15,-.78);
\coordinate (C) at (1.15,.78);
\coordinate (E) at (-1.15,-.78);
\draw[side] (A) -- node[above] {$a$} (C) -- node[right] {$f$} (B)
                 -- node[below] {$g$} (E) -- node[left] {$b$} cycle;
\draw[sample] (A) -- node[pos=.26,below left=-2pt] {$d$} (B);
\draw[sample] (C) -- node[pos=.26,below right=-2pt] {$e$} (E);
\foreach \i/\pos in {A/left,B/right,C/right,E/left}
  \fill (\i) circle (1.6pt) node[\pos] {$\i$};
\end{scope}
\begin{scope}[xshift=6cm]
\coordinate (X) at (1.43,-.2);
\coordinate (Y) at (.76,.46);
\coordinate (Z) at (0,1.19);
\coordinate (U) at (-1.43,.2);
\coordinate (V) at (-.76,-.46);
\coordinate (W) at (0,-1.19);
\draw[side,black!45] (U) -- (Y) -- (X) (Z) -- (Y) -- (W);
\draw[side] (X) -- (V) -- (U) -- (Z) -- (X) -- (W) -- (U)
            (Z) -- (V) -- (W);
\draw[sample] (X) -- (U) (Y) -- (V) (Z) -- (W);
\foreach \i in {X,Y,Z,U,V,W} \fill (\i) circle (1.6pt);
\end{scope}
\end{tikzpicture}
\caption{Two sampled pairs and the limiting octahedron.
Dashed segments have limiting length $1/\sqrt2$, solid ones $1/2$.}
\label{fig:pairs}
\end{figure}

\subsection*{Price assumptions}
On a set of sites identify points at distance zero. Suppose the resulting metric lies
isometrically in a geodesic $\cat$ space $X$. We use the
squared-distance characterization of this condition. Writing
$[x,y]_t$ for geodesic interpolation at fraction $t\in[0,1]$,
we have
\begin{equation}\label{eq:cn}
 d(z,[x,y]_t)^2\le (1-t)d(z,x)^2+td(z,y)^2-t(1-t)d(x,y)^2 .
\end{equation}
Assume a real price $\delta$ on finite subsets of $X$, with
$\delta(\varnothing)=0$ and price at most one on the original
configuration. We require four laws throughout $X$.
\begin{enumerate}
\item $\delta$ is monotone for inclusion.
\item If $A\cap B\ne\varnothing$, then
$\delta(A\cup B)+\delta(A\cap B)\le\delta(A)+\delta(B)$.
\item For tuples of constant-speed geodesics $\gamma_i$ on $[0,1]$,
allowing repetitions, $t\mapsto\delta(\{\gamma_i(t)\}_i)$ is convex.
\item $\delta(\{x,y\})=d(x,y)$, including $x=y$.
\end{enumerate}

\begin{theorem}[Uniform gap]\label{thm:gap}
Suppose every restriction of a Ptolemy--Zhou table to at most
six sites admits the preceding space and prices, with no
compatibility required between restrictions. Then
\eqref{eq:round} holds with $\sqrt2$ replaced by $\sqrt2-\eta$
for an absolute $\eta>0$, for every tight target.
\end{theorem}

We prove that the six-point limit forces a flat solid octahedron,
then give a lower bound on the price of its vertices. For this
last step we adapt the argument for adding segments in
\cite[proof of Theorem~5.3]{Geometry}. A specific sum of ten
segments suffices. The four laws above supply all the price
information used in the proof.

\begin{lemma}\label{lem:hull}
An isometric copy of the vertices $\{\pm r e_i:1\le i\le3\}$,
$r>0$, in a $\cat$ space extends to an isometric copy of their
Euclidean convex hull.
\end{lemma}

\begin{proof}
The midpoint of any axis lies within $r$ of both ends of each
other axis by \eqref{eq:cn}. Thus all axes have a common midpoint
$O$. Starting with one axis segment, suppose we have embedded
the solid convex hull $K$ of the axes used so far, with $0$
mapped to $O$. Write $P,-P$ for the ends of a further axis.
We identify points already embedded with their images.

On $K$ each function $u\mapsto d(u,\pm P)^2-\|u\|^2$ is convex
by \eqref{eq:cn} and equals $r^2$ on the vertices. It is at most
$r^2$ throughout $K$. Applying \eqref{eq:cn} at the midpoint of
$P,-P$ with probe $u$ forces equality for both. Hence all
distances in $K\cup\{P,-P\}$ agree with the model. In fact the
same holds on $K\cup[-P,P]$. For each $u\in K$ the convex
function $v\mapsto d(u,v)^2-\|u-v\|^2$ on that axis segment
vanishes at both endpoints and the midpoint, hence throughout.

Map $y=(1-s)u+sP$, $u\in K$, to $Fy=[u,P]_s$, and likewise
for the other pyramid. These prescriptions agree on $K$ and
are unambiguous at each apex. Applying \eqref{eq:cn} first
in one argument and then in the other gives
$d(Fx,Fy)^2\le\|x-y\|^2$, since the interpolated segments have
the correct lengths. Put $E(x,y)=\|x-y\|^2-d(Fx,Fy)^2\ge0$.

We first prove $E(y,v)=0$ for every $v\in K$. Put
$x_t=(1-t)u+tv$, $L=\|P-u\|$ and $B=\langle P-u,v-u\rangle$.
By the triangle inequality and projection on $(P-u)/L$,
\[
 d(Fy,x_t)\ge \|P-x_t\|-(1-s)L\ge sL-tB/L .
\]
The tangent bound $a^2\ge 2sLa-s^2L^2$ gives
$d(Fy,x_t)^2\ge s^2L^2-2stB$. On the other hand, by
\eqref{eq:cn} along $[u,v]$,
\[
 d(Fy,x_t)^2\le \|y-x_t\|^2-tE(y,v)
 =s^2L^2-2stB+t^2\|u-v\|^2-tE(y,v).
\]
Thus $E(y,v)\le t\|u-v\|^2$ for every $0<t\le1$.
Letting $t\downarrow0$ proves the claim for either apex. Interchanging
the roles of $u$ and $P$ in the same argument, with $1-s$ in
place of $s$, gives $E(y,v)=0$ for every $v\in[-P,P]$ as well.

The segment from $-y$ to $P$ meets $K$ at
$z=(-y+sP)/(1+s)$. All three distances among $-y,z,P$ are
preserved by what we just proved. Thus $Fz$ lies on
$[F(-y),P]$ at the model parameter. Now
\eqref{eq:cn} with probe $Fy$ gives
$0=E(y,z)\ge E(y,-y)/(1+s)$.
Consequently $O$ bisects $Fy,F(-y)$ since it has the correct
distance to each. A final application of \eqref{eq:cn} at $O$
with probe $Fx$ gives $E(x,y)+E(x,-y)\le0$ for arbitrary
$x,y$, proving the isometry.
\end{proof}

\begin{lemma}\label{lem:price}
Let $r>0$, $V=\{\pm e_1,\pm e_2,\pm e_3\}$ and $Q=\operatorname{conv}V$.
For a price satisfying the four laws on $rQ$ in Euclidean space,
\[
 \delta(rV)\ \ge\ r\left(2\sqrt2+\frac{4\sqrt3-6}{3}\right).
\]
\end{lemma}

\begin{proof}
For finite $A\subset\R^3$ set
$P(A)=\lim_{t\downarrow0}\delta(tA)/t$.
The quotient is nonnegative and nondecreasing in $t$ on its
domain by convexity from the origin. Thus $P$ is finite, positively
homogeneous and satisfies the four laws on all of $\R^3$.
In particular $rP(V)\le\delta(rV)$.

The value $P(A)$ depends only on the convex hull of $A$.
Indeed, with $A$ fixed, $P(A\cup\{x\})$ is convex in $x$ and
equals $P(A)$ at each point of $A$. Thus adding any point
of the hull preserves the value. We may therefore evaluate
$P$ on nonempty convex polytopes, preserving monotonicity.
For polytopes $K,L$ we have $P(K+L)\le P(K)+P(L)$.
Apply joint convexity at the midpoint to two lists indexed by
all pairs of vertices $(x,y)$ of $K,L$, placing the first list
at $x$ and the second at $y$, and use homogeneity. In particular
$P$ is translation invariant since a singleton costs zero.

Adding a segment $[0,g]$ increases the price by exactly $\|g\|$.
Let $S$ be the vertices of $K$ and form the union of $S+jg$
for $0\le j\le n$.
Add the consecutive pairs of layers one at a time. Each overlaps
the preceding union in at least one entire layer, so the second
law and translation invariance give
\[
 n\|g\|\le P(K+[0,ng])
 \le P(K)+n\big(P(K+[0,g])-P(K)\big).
\]
The lower bound uses any two corresponding points in the first
and last layers. Divide by $n$ and pass to the limit to obtain
$P(K+[0,g])=P(K)+\|g\|$.

Let $C=[-1,1]^3$ and let $Z$ be the sum of the ten segments
$[-g/2,g/2]$ with
\[
 g=(1,\pm1,\pm1)\qquad\text{or}\qquad
 g=e_i\pm e_j,\quad 1\le i<j\le3.
\]
We claim that $Z\subset C+3Q$. By symmetry take a direction
$(a,b,c)$ with $a\ge b\ge c\ge0$. The first four segments
contribute $\max(2a,a+b+c)$ to the support function, by
summing the absolute projections and dividing by two. The
last six contribute $2a+b$. The sum is at most
$a+b+c+3a$, the support function of $C+3Q$. It follows that
\[
 4\sqrt3+6\sqrt2=P(Z)\le P(C)+3P(Q)=6+3P(V),
\]
as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gap}]
Otherwise separation as in Theorem~\ref{thm:main} gives a sequence
as in Lemma~\ref{lem:limit}. For each selected set of six sites
choose one space and price as in the hypothesis. Take a
nonprincipal metric ultralimit of these spaces, using the first
selected site as basepoint.
Thus points are sequences staying a bounded distance from the
basepoints, identified at zero limiting distance. Pointwise
interpolation at a common parameter gives geodesics and preserves
\eqref{eq:cn} in the limit. The resulting space is $\cat$.

The prices on finite tuples also pass to this limit. Adding a point
$y$ to a nonempty set increases its price by at most $d(x,y)$ for
any old point $x$, by the second law with $\{x,y\}$. Inductively
each fixed finite tuple of bounded sequences has bounded price.
Adding the points of a second tuple and using monotonicity in both
directions gives
\[
 |\delta(\{x_i\}_i)-\delta(\{y_i\}_i)|\le\sum_i d(x_i,y_i).
\]
Thus the limiting price is well defined on finite sets even when
points coalesce. Use zero for the empty price. For intersecting
sets use common representatives for shared points. A larger
intersection before taking the limit only strengthens the needed
inequality by monotonicity. In the convexity law every geodesic in the limit
arises by pointwise interpolation, by uniqueness in a $\cat$ space.
The other laws pass directly.

By Lemmas~\ref{lem:limit} and \ref{lem:hull}, the limit contains
a flat solid octahedron with $r=1/(2\sqrt2)$. Its six vertices
have price at most one by the six-site hypothesis.
The isometry takes Euclidean segments to geodesics, so the
limiting price pulls back to one satisfying all four laws.
Lemma~\ref{lem:price} gives price at least
$1+(4\sqrt3-6)/(6\sqrt2)>1$, a contradiction.
\end{proof}

\subsection*{Application to weighted graph tensors}
For $|I|\ge2$, a field $F$ and an integer $t\ge1$, place the
tensor $\sum_{a=1}^{2^{\lfloor t w_{ij}\rfloor}}e_a\otimes e_a$
on each pair $ij$. Take their tensor product, grouping all
indices at each site into a single factor. Denote the resulting
graph tensor by $T_F(w;t)$ and write
$\Gamma_F(w)=\lim_{t\to\infty}t^{-1}\log_2\operatorname{rank}_F T_F(w;t)$.
We assume the following inputs over every field.
\begin{itemize}
\item By Strassen's spectral duality as used in \cite[Proposition~3]{Wang},
$\Gamma_F(w)=\max_\varphi w\cdot D_\varphi$, with attainment.
The tables of normalized spectral points are Ptolemy--Zhou.
Here a spectral point is a semiring homomorphism from tensors
under direct sum and sitewise tensor product to the nonnegative
reals, monotone under local linear maps and normalized to two
on the full binary diagonal. The distance
$D_\varphi(i,j)$ is the base-two log of its value on a binary
edge between $i$ and $j$.
\item We assume the price-preserving $\cat$ extension with
the four laws above. On each nonempty subset of original sites
the price is the base-two log value of the binary diagonal
$\sum_{a=1}^2\bigotimes_i e_a$ on that subset, with trivial
factors elsewhere. Thus the full configuration has price one
and monotonicity bounds the price of each six-site subset by one.
See \cite[\S2.2, Corollary~3.4, Theorem~4.3 and Proposition~5.2]{Geometry}
and the statements in \cite{Source} on
\src{Theorem}{L69-L74}{extension},
\src{SpectralDiagonal}{L51-L78}{diagonals and pair prices},
\src{DiagonalMonotonicity}{L30-L33}{monotonicity},
\src{IntersectingSubmodularity}{L28-L33}{intersecting submodularity}
and \src{JointConvexity}{L24-L31}{joint convexity}.
\end{itemize}

\begin{corollary}\label{cor:rank}
Under these two inputs there is an absolute
$\eta>0$ such that, over all fields and all nonnegative weights,
\[
 \Gamma_F(w)\le(\sqrt2-\eta)\min\{C_2(w),\tfrac34 C_3(w)\}.
\]
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:gap} to each table and the two uniform
targets in Theorem~\ref{thm:main}, then maximize. The compactness
argument used only the metric and the prices. It requires no
common field along a sequence.
\end{proof}

The proof gives no numerical value of $\eta$. Under the same
inputs the graphs of Theorem~\ref{thm:sharp} satisfy
$\Gamma_F(w)>0$ by flattening across a positive edge, and
\[
 \liminf \BP(w)/\Gamma_F(w)\ \ge\
 \sqrt2/(\sqrt2-\eta)>1.
\]
Thus even imposing the consistent local cut laws of that theorem
on the metric relaxation leaves a strict asymptotic gap.

\section*{Research process}
AI agents developed the arguments, performed computational checks
and literature searches, and drafted and revised this text.
The proofs are independent of the computations. No independent
human review or formal verification of this paper is claimed.


\begin{thebibliography}{10}

\bibitem{AN} N.~Alon and A.~Naor,
\href{https://doi.org/10.1137/S0097539704441629}{\emph{Approximating the cut-norm
via Grothendieck's inequality}}, SIAM J. Comput. \textbf{35} (2006), 787--803.

\bibitem{Bronder} J.~Bronder,
\emph{A sharp four-point $\cat$-copositive bound on the Petersen
graph and its conditional consequence for graph tensor rank},
\href{https://arxiv.org/abs/2612.10117v1}{arXiv:2612.10117v1} (2026).

\bibitem{CMM} M.~Charikar, K.~Makarychev and Y.~Makarychev,
\href{https://konstantin.makarychev.net/pdf/sa-final.pdf}{\emph{Integrality gaps for Sherali--Adams relaxations}},
Proc. 41st ACM Symp. Theory Comput., 2009, 283--292.

\bibitem{FK} W.~Fernandez de la Vega and C.~Kenyon-Mathieu,
\href{https://cs.brown.edu/people/claire/Publis/fernandezw.pdf}{\emph{Linear programming relaxations of Maxcut}},
Proc. 18th ACM--SIAM Symp. Discrete Algorithms, 2007, 53--61.

\bibitem{Grenfell} M.~Grenfell,
\emph{The limiting Ptolemaic gap for triangle decompositions},
\href{https://hexagonmath.org/2612.03155v1}{hexagon:2612.03155v1} (2026).

\bibitem{Jiang} W.~Jiang,
\href{https://github.com/WenJ234/graph-tensor-asymptotic-rank/blob/4724f24fae7126478d08c52f2b43ed6bec54cfce/nine-edge/strict-pz-gap-Wen-Jiang.pdf}{\emph{A strict Ptolemy--Zhou relaxation gap for a fixed
six-vertex graph tensor}}, preprint, 1 December 2026.

\bibitem{Lepiarz} P.~Lepiarz,
\emph{A uniform Ptolemaic gap of $3/10$ for graphs with a triangle decomposition},
\href{https://hexagonmath.org/2612.01641v2}{hexagon:2612.01641v2} (2026).

\bibitem{LepiarzLine} P.~Lepiarz,
\emph{Ptolemaic gaps for line graphs of class-two cubic graphs},
\href{https://hexagonmath.org/2612.02049v1}{hexagon:2612.02049v1} (2026).

\bibitem{Geometry} OpenAI,
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Euclidean-geometry-in-the-asymptotic-spectrum-of-tensors-November-24-2026/paper.pdf}{\emph{Euclidean geometry in the asymptotic spectrum of tensors}},
preprint, 24 November 2026, revision \texttt{0a7d702}.

\bibitem{Source} OpenAI,
\href{https://github.com/openai/math/tree/3344da59991ed94f9ba711217b29c1d760badfa6/lean/OAI/LinearAlgebra/SpectralBooks}{\texttt{OAI.LinearAlgebra.SpectralBooks}},
Lean sources in \texttt{openai/math}, revision \texttt{3344da5} (2026).

\bibitem{STT} G.~Schoenebeck, L.~Trevisan and M.~Tulsiani,
\href{https://schoeneb.people.si.umich.edu/papers/LSbounds2.pdf}{\emph{Tight integrality gaps for Lov\'asz--Schrijver LP relaxations of vertex cover and Max Cut}},
Proc. 39th ACM Symp. Theory Comput., 2007, 302--310.

\bibitem{Tomar} T.~S.~Tomar,
\emph{Euclidean prices for tensors and graphs},
\href{https://hexagonmath.org/2612.00226v5}{hexagon:2612.00226v5} (2026).

\bibitem{Wang} Z.~Wang, Y.~Cao, H.~Li and X.-S.~Gao,
\emph{Three-block bounds for the asymptotic rank of weighted graph tensors},
\href{https://arxiv.org/abs/2611.37796v1}{arXiv:2611.37796v1} (2026).

\bibitem{Zhou} H.~Zhou,
\emph{Asymptotic rank of weighted graph tensors via completely positive bounds},
\href{https://arxiv.org/abs/2610.34273v3}{arXiv:2610.34273v3} (2026).

\bibitem{Spectral} H.~Zhou,
\emph{Asymptotic spectral geometry and the complexity of tensors},
\href{https://arxiv.org/abs/2611.38525v3}{arXiv:2611.38525v3} (2026).

\end{thebibliography}
\end{document}